\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,pdftitle={Optimal symmetric face turns and a faster clockwise walk on the Rubik's Cube},pdfauthor={Dmitri Poddubny}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Rea}{\operatorname{Re}}

\title[Face turns on the Rubik's Cube]{Optimal symmetric face turns\\ and a faster clockwise walk on the Rubik's Cube}
\author{Dmitri Poddubny}
\thanks{ORCID: \href{https://orcid.org/0009-0006-5416-1477}{0009-0006-5416-1477}}
\date{Preprint, January 2027}

\begin{document}
\begin{abstract}
We scramble a Rubik's Cube by independent random face turns and ask which probabilities of the $18$ turns make the distance to the uniform distribution decay fastest in the long run.
If every turn is as likely as its inverse, there is exactly one best choice: all faces are equally likely, and a share of $(\sqrt{97}-4)/27\approx21.7\%$ of the turns are half turns. The $n$th root of the distance then tends to
$(131+\sqrt{97})/162\approx0.86944$, compared with $8/9\approx0.88889$ for equally likely turns. Without the condition on inverses one can do better: if quarter turns are only made clockwise, and $21.5\%$ of the turns are half turns, the limit is
$1043/1200\approx0.86917$. We do not know the best choice without this condition. The results concern the limit of many moves, not the number of moves needed to reach a given distance. The proofs are computer-assisted and use matrix bounds from an earlier paper of the author.
\end{abstract}
\maketitle

\section{Results}
Let $G$ be the group of the $3\times3\times3$ Rubik's Cube, generated by the clockwise quarter turns $g_f$ of the six faces $f$. Let $\mu$ be a probability measure on the identity and the $18$ face turns $g_f,g_f^{2},g_f^{-1}$. We start with the
solved cube and make independent random moves with the law $\mu$. Let $d_n(\mu)$ be the total variation distance between the distribution after $n$ moves and the uniform distribution on $G$, and let
\[
  r(\mu)=\lim_{n\to\infty}d_n(\mu)^{1/n}
\]
be the \emph{rate}; a smaller rate means faster mixing in the long run. Let $P_\mu$ be the transition operator on $\ell^2(G)$, $(P_\mu v)(x)=\sum_g\mu(g)v(xg)$, and let $J$ be the projection onto the constants. All rows of the matrix $P_\mu^n-J=(P_\mu-J)^n$ are translates of each other, so its
norm on $\ell^\infty(G)$ is $2d_n(\mu)$. By Gelfand's formula the limit exists, and $r(\mu)$ is the spectral radius of $P_\mu$ on the space $\ell^2_0(G)$ of functions with mean zero.

Call $\mu$ \emph{symmetric} if $\mu(g)=\mu(g^{-1})$ for all $g$; then $P_\mu$ is self-adjoint. For $0\le h\le1$ let $\mu_h$ be the symmetric law that chooses a face uniformly and turns it by $180^\circ$ with probability $h$ and by $90^\circ$ or $270^\circ$ with probability
$(1-h)/2$ each. For equally likely turns, $h=\frac13$, Qu \cite{Qu26} and independently \cite{Pod27a} proved $r(\mu_{1/3})=8/9$.

\begin{theorem}[computer-assisted]\label{thm:sym}
Let $h^*=(\sqrt{97}-4)/27=0.2166\ldots$ For every symmetric law $\mu$ on the identity and the $18$ face turns,
\[
  r(\mu)\ge r(\mu_{h^*})=\frac{131+\sqrt{97}}{162}=0.86943\ldots,
\]
with equality only for $\mu=\mu_{h^*}$.
\end{theorem}

For $0<h<1$ let $\nu_h$ be the \emph{clockwise} law: it chooses a face uniformly and turns it by $180^\circ$ with probability $h$ and clockwise by $90^\circ$ with probability $1-h$.

\begin{theorem}[computer-assisted]\label{thm:cw}
For $h=\frac{43}{200}$ we have $r(\nu_h)=\dfrac{5+h}6=\dfrac{1043}{1200}=0.86916\ldots<r(\mu_{h^*})$.
\end{theorem}

So the condition $\mu(g)=\mu(g^{-1})$ in Theorem~\ref{thm:sym} cannot be dropped. The gain proved in Theorem~\ref{thm:cw} is small. Numerical computations suggest a larger, but still modest gain; see Section~\ref{sec:open}.

\begin{table}[h]
\centering
\begin{tabular}{lcc}
\toprule
Law of a move & Rate & Source\\
\midrule
all $18$ turns equally likely & $8/9\approx0.88889$ & \cite{Qu26,Pod27a}\\
best symmetric law, $21.7\%$ half turns & $0.86944$ & Theorem~\ref{thm:sym}\\
clockwise only, $21.5\%$ half turns & $0.86917$ & Theorem~\ref{thm:cw}\\
one step of face memory, symmetric, equal angles & $0.85480$ & \cite{Long27a}\\
\bottomrule
\end{tabular}
\medskip
\caption{Rates, rounded. In the last line the moves are not independent; the face depends on the previous face.}
\end{table}

\emph{What the results do not say.} The rate describes the late phase, when the cube is almost mixed and the last trace of the starting position fades. The distance decreases by a factor of ten about every $19.5$ moves for equally likely turns, every $16.5$ moves for $\mu_{h^*}$ and every $16.4$ moves for
$\nu_{43/200}$. The early phase is different. There the number of different scrambles matters, and a law with unequal probabilities produces fewer of them. So a smaller rate does not mean that the distance falls below a given level, such as $1/4$, after fewer moves. For equally likely turns this takes $27$ moves, according to
strong statistical evidence \cite{Qu26}; we have not estimated this number for other laws.

\emph{Related work.} Boyd, Diaconis and Xiao \cite{BDX04} asked for the fastest mixing reversible Markov chain on a given graph and observed that this is a convex problem; symmetries were used in \cite{BDPX09}. Theorem~\ref{thm:sym} solves the problem for reversible walks with independent face turns on the cube group.
For a fixed share of half turns of at least $499/1501$, Long \cite{Long27b} proved that choosing the faces uniformly is optimal among symmetric laws, by the same averaging over the rotations of the cube. Long \cite{Long27a} also found the best rate among symmetric rules that remember the previous face and choose the three angles with equal probability.
That a nonreversible chain can converge faster than a reversible one is well known \cite{CLP99,DHN00}; Theorem~\ref{thm:cw} is an example with face turns.

\section{Symmetric laws}
The proof of the inequality uses one result of \cite{Pod27b}, which rests on computer-assisted matrix bounds: $1-\lambda_2(P_{\mu_h})$ has its only maximum on $0\le h<1$ at $h=h^*$, with the value $(31-\sqrt{97})/162$. Here $\lambda_2(P_\mu)$ is the largest eigenvalue on $\ell^2_0(G)$.

\begin{proof}[Proof of Theorem~\ref{thm:sym}]
Let $\mu$ be symmetric. Each of the $24$ rotations $\rho$ of the whole cube induces an automorphism of $G$ that permutes the six $g_f$. For the image $\mu_\rho$ of $\mu$ the operator $P_{\mu_\rho}$ is unitarily equivalent to $P_\mu$.
In the average of the $\mu_\rho$ all clockwise quarter turns have the same weight, all half turns have the same weight, and by symmetry the anticlockwise turns have the weight of the clockwise ones. So its operator is $wI+(1-w)P_{\mu_h}$ with $w=\mu(1)$ and some $h\in[0,1]$. Since
$\lambda_2(P_\mu)=\max_v\langle P_\mu v,v\rangle$, over unit vectors $v\in\ell^2_0(G)$, is a maximum of affine functions of $\mu$, it is convex, and
\[
  r(\mu)\ge\lambda_2(P_\mu)\ge w+(1-w)\lambda_2(P_{\mu_h})\ge\lambda_2(P_{\mu_{h^*}})=\tfrac{131+\sqrt{97}}{162}.
\]
For $h=1$ we have used that $\lambda_2(P_{\mu_1})=1$, since half turns are even permutations of the corners. Equality requires $w=0$ and $h=h^*$. A quarter turn has the eigenvalues $1,\pm i,-1$, for which $\frac{1-h}2(g+g^{-1})+hg^2$ equals $1,-h,2h-1$. So all eigenvalues of $P_{\mu_{h^*}}$ are at least $2h^*-1>-0.57$, and
$r(\mu_{h^*})=\lambda_2(P_{\mu_{h^*}})$.

Now let $r(\mu)=r(\mu_{h^*})=:\lambda$, so $w=0$ and $h=h^*$, since $\lambda<1$. Let $v\in\ell^2_0(G)$ be a unit vector with $P_{\mu_{h^*}}v=\lambda v$. The average over $\rho$ of the numbers $\langle P_{\mu_\rho}v,v\rangle\le\lambda$ is $\lambda$, so all of them are $\lambda$. For the trivial rotation this gives $P_\mu v=\lambda v$, because $\lambda I-P_\mu\ge0$ on $\ell^2_0(G)$.

Let $W$ be the space of all solutions of $P_{\mu_{h^*}}v=\lambda v$ that depend only on the positions of one corner sticker and one edge sticker. (For a sticker $s$ these are functions of $x^{-1}s$; right translations preserve this class of functions.) There are $24^2=576$ positions, and $G$ acts transitively on them. Consider the restrictions to $W$ (as maps from $W$ to $\ell^2(G)$) of the
thirteen operators $\frac12(g_f+g_f^{-1})$, $g_f^2$ and $I$. We claim that up to a factor they satisfy only one linear relation, $P_{\mu_{h^*}}-\lambda I=0$. Its coefficients have the sum $1-\lambda\ne0$. The relation $P_\mu-P_{\mu_{h^*}}=0$ on $W$ has coefficients with sum $0$, so they all vanish, and $\mu=\mu_{h^*}$.

To prove the claim, put $s=\sqrt{97}$. On the functions of the positions the operator $324(P_{\mu_{h^*}}-\lambda I)$ is the matrix
\[
  (31-s)\sum_f(g_f+g_f^{-1})+(2s-8)\sum_fg_f^2-(262+2s)I
\]
over $\Z[s]$. Its kernel has dimension at least $4$: two functions of the edge sticker alone, and two more that belong to the largest root of the quartic in \cite[Section 2.2]{Pod27b}. We reduce modulo the prime ideal $(10007,s-1724)$; note that $1724^2\equiv97$ modulo $10007$. The reduced matrix has a kernel of dimension exactly $4$, so $\dim W=4$, and the
reduced kernel is the reduction of $W$. On it the thirteen reduced operators have rank $12$. The rank cannot increase under reduction, so it is at least $12$ over $\mathbb Q(s)$.
\end{proof}

\section{Clockwise turns}
Fix $h=\frac{43}{200}$ and write $P=P_{\nu_h}$, $R=\frac{5+h}6=\frac{1043}{1200}$.

\emph{Lower bound.} Each sticker of an edge piece points along one of the three axes. Let $(a,b)$, $a\ne b$, be the axes of the two stickers of one piece. Half turns do not change the axes. A quarter turn, in either direction, changes them only if its face contains the piece; then the axis of this
face stays and the other one is replaced by the third axis. So the pair $(a,b)$ walks on a hexagon and moves to each neighbour with probability $(1-h)/6$. As in \cite{Qu26,Pod27b}, this gives the eigenvalue $1-\frac{1-h}6=R$. Hence $r(\nu_h)\ge R$.

\emph{Upper bound.} Let $H=(\Z_3\wr S_8)\times(\Z_2\wr S_{12})\supset G$. All representations are unitary. Every irreducible representation of $G$ occurs in the restriction of an irreducible representation $V$ of $H$, a \emph{cube case}. The $12$ characters of $H$ that are trivial on $G$ are the only irreducible representations of $H$ whose restriction contains the trivial one. Let $c$ be a corner of the cube, and let $P_c$ be the average of
$(1-h)g_f+hg_f^2$ over the three faces at $c$. Each face has four corners, so $P=\frac18\sum_cP_c$. The three faces at $c$ move $7$ corners and $9$ edges, and $V$ splits into irreducible representations of $(\Z_3\wr S_7)\times(\Z_2\wr S_9)$, the \emph{three-face cases}.
The $24$ rotations of the whole cube lie in $H$, permute the corners transitively and carry clockwise turns to clockwise turns. So the operators $P_c$ for different $c$ are unitarily equivalent on $V$, and it is enough to bound one of them. Let
\[
  w(A)=\max_{\|v\|=1}|\langle Av,v\rangle|=\max_\theta\lambda_{\max}\bigl(\Rea(e^{-i\theta}A)\bigr)
\]
be the numerical radius, where $\Rea A=\frac12(A+A^*)$. It is a norm, it bounds the spectral radius, and for a direct sum it is the maximum over the summands.

Let $E_f=\frac14(1+g_f+g_f^2+g_f^3)$, let $Q$ be the average of the $E_f$ over all faces and $Q_c$ that over the faces at $c$.

\begin{lemma}\label{lem:T}
If $Q\le0.888$ on a cube case, then $w(P)\le0.86839$ on it. The same holds for $Q_c$ and $P_c$ on a three-face case.
\end{lemma}
\begin{proof}
For a unit vector $v$ let $q=\langle Qv,v\rangle$. On the eigenspaces of $g_f$ for $1,\pm i,-1$ the operator $(1-h)g_f+hg_f^2$ equals $1$, $-h\pm(1-h)i$, $2h-1$. So $\langle Pv,v\rangle=q+(1-q)z$, where $z$ lies in the triangle with the vertices $-h\pm(1-h)i$ and $2h-1$. For fixed $z$ the modulus is convex in $q$, and for fixed $q$ it is convex in $z$. So
it is largest at $q\in\{0,0.888\}$ and at a vertex. The largest of these values is $|0.888+0.112\,(-h+(1-h)i)|=0.86838\ldots$
\end{proof}

We use the following bounds of \cite[Proposition A.1]{Pod27b}, proved there by computer. Cases are considered up to complex conjugation and up to characters of $H$ that are trivial on $G$. Since $P$ and $P_c$ have real coefficients, this does not change numerical and spectral radii. ``Nontrivial'' means: not equivalent to the trivial representation in this sense. Labels are written as in \cite{Pod27b,JamesKerber81}.
\begin{enumerate}
\item[(i)] $Q_c<0.888$ on all three-face cases, except possibly for $13$ cases of three types: six of type I; five of type II, namely $(7|-|-)(6|3)$, $(7|-|-)(5|4)$, $(6|1|-)(7|1,1)$, $(6|1|-)(7|2)$, $(6|1|-)(7,1|1)$; and two of type III, $A=(6,1|-|-)(7|1,1)$ and $B=(7|-|-)(7|2)$.
\item[(ii)] There are $355$ cube cases that contain a case of type I. On $350$ of them $Q<0.888$. The others are the trivial one and $(8|-|-)(11|1)$, $(7,1|-|-)(11|1)$, $(7|1|-)(11,1|-)$, $(7|1|-)(11|1)$. These four occur in the space of functions of the positions of one corner sticker and one edge sticker \cite[Appendix A.4]{Pod27b}.
\item[(iii)] There are $72$ further cube cases that contain a case of type III. On $55$ of them $Q<0.888$. The other $17$ have the corner label $(6,1|1|-)$.
\end{enumerate}

Three computations are new.

\emph{(a) Type II and $A$.} On the five cases of type II we have $w(P_c)\le t:=0.868928$, and on $A$ we have $w(P_c)\le t_A:=0.870608$. Here the matrices have order at most $441$. For $1440$ equally spaced angles $\theta$ we factor $T-10^{-8}-\Rea(e^{-i\theta}P_c)$ in double precision by the Cholesky method, with $T=0.868925$, respectively $T=0.870605$.
The standard backward error bound \cite[Theorem 10.3]{Higham02}, together with the errors of the entries, which are sums of products of sparse unitary matrices, stays below $10^{-9}$. So $\Rea(e^{-i\theta}P_c)<T$. The numbers $\langle P_cv,v\rangle$ then lie in a regular polygon with $1440$ sides, and $w(P_c)$ is at most the above numbers divided by $\cos(\pi/1440)$, that is, $0.8689271$ and $0.8706071$. Two further programs, written independently of ours and of each other, one of them with a test in integer arithmetic, give the sharper values $w(P_c)<0.8689126$ and $w(P_c)<0.8705949$; see the section on AI tools.

\emph{(b) The edge sticker.} On functions of the position of one edge sticker, $1200\,P$ is an integer matrix of order $24$ with the characteristic polynomial
\begin{multline*}
  (x-1200)(x-1043)^2(x-957)^3(x-729)^2(x-643)^3(x-572)\\
  \cdot(x^2-1671x+732596)^3(x^2-1357x+508400)^3 .
\end{multline*}
The roots of the quadratic factors are not real and have modulus less than $957$. So on functions of mean zero the spectral radius is $\frac{1043}{1200}=R$.

\emph{(c) A corner and an edge sticker.} The functions of the positions of one corner sticker and one edge sticker form a space of dimension $576$. On the orthogonal complement of the functions in (b), which is invariant because $G$ acts by unitary operators, we computed $(1200\,P)^{256}$ in integer arithmetic. Its Frobenius norm gives
$\|P^{256}\|^{1/256}<0.8632$. So the spectral radius on this complement is less than $R$.

\begin{proof}[Proof of Theorem~\ref{thm:cw}]
Let $V$ be a nontrivial cube case. If $Q<0.888$ on $V$, then the spectral radius of $P$ on $V$ is at most $0.86839<R$ by Lemma~\ref{lem:T}. If $V$ is one of the four nontrivial exceptions in (ii), it is at most $R$ by (b) and (c).

If $V$ contains no case of type I or III, then $w(P_c)\le t$ on every three-face constituent, by Lemma~\ref{lem:T} or by (a). So $w(P)\le\frac18\sum_cw(P_c)\le t<R$.

There remain the $17$ cases in (iii). We argue as in \cite{Pod27b}. We choose the representative with the corner label $(6,1|1|-)$. In $V$ exactly one corner piece carries a nontrivial character of $\Z_3$. Let $V_{c'}$ be the subspace where it is at the corner $c'$; then $V$ is the orthogonal sum of the eight spaces $V_{c'}$. Let $c'$ be opposite to $c$. The three faces at $c$ neither move nor twist the corner piece at $c'$, so $P_c$
preserves $V_{c'}$ and its complement. Type I does not occur in $V$. On $V_{c'}$ the corner label restricts to $(6,1|-|-)$, and on the complement to $(6|1|-)$ or $(5,1|1|-)$. So $B$, with corner label $(7|-|-)$, does not occur in $V$, and $A$ occurs only in $V_{c'}$. So for a unit vector $v$ with components $v_{c'}$,
\[
  |\langle P_cv,v\rangle|\le t+(t_A-t)\|v_{c'}\|^2 .
\]
The average over the eight corners $c$ gives $w(P)\le t+\frac18(t_A-t)<0.86914<R$.
\end{proof}

\section{What remains open}\label{sec:open}
\emph{The best clockwise law.} Let $s(h)$ be the spectral radius of $P_{\nu_h}$ on the complement in (c). Then $r(\nu_h)$ is at least $\frac{5+h}6$ and at least $s(h)$. Numerically, $s(h)$ decreases near $h=0.186$, and the two bounds are equal at $h\approx0.1857$, where both are about $0.86428$.
We conjecture that near this point $r(\nu_h)$ is the larger of the two, and that this point is the best clockwise law. The matrix bounds used above are not sharp enough to prove this. For other $h$ other functions can be slower: the sign of the permutation of the corners has the eigenvalue $2h-1$, which is the slowest mode known to us for small $h$.

\emph{Mixed laws.} If quarter turns are clockwise with probability $p$ and anticlockwise with probability $1-p$, the corresponding points have the values $0.8643$ for $p=1$, $0.8650$ for $p=0.95$ and $0.8657$ for $p=0.9$. This suggests that one should turn in one direction only.

\emph{All laws.} For laws that are not symmetric the averaging argument of Theorem~\ref{thm:sym} fails, since the rate is not a convex function of the law: $\nu_{43/200}$ and the law with the opposite direction of turning have the same rate $\frac{1043}{1200}$, and their midpoint $\mu_{43/200}$ has a larger one by Theorem~\ref{thm:sym}.
We do not know the smallest rate among all laws on the $18$ turns.

\section*{Code}
The programs for (a), (b), (c), for the rank in Section~2 and for the numbers in Section~\ref{sec:open} run in about a minute on a laptop. They are available, with the two independent programs mentioned in (a), at \href{https://github.com/dpodd/rubiks-cube-faster-scramble}{github.com/dpodd/rubiks-cube-faster-scramble}. The large certificates behind (i)--(iii) are part of \cite{Pod27b}.
Theorems~\ref{thm:sym} and~\ref{thm:cw} are not formalized in Lean. The result on the laws $\mu_h$ used in Section~2 is formalized in \cite{Pod27b}, with the matrix bounds as hypotheses.

\section*{Use of AI tools}
The results, the proofs, the programs and the text of this paper were produced by Claude (Anthropic) working with the author, who takes responsibility for the content. Astra~6.3 (OpenAI) refereed a draft. It found no error in the theorems, recomputed all numbers with its own programs before reading ours, and pointed out gaps in the
numerical arguments and a wrong statement in Section~\ref{sec:open}, which have been repaired. The reduction modulo $10007$, the example for nonconvexity and the integer test in (a) are due to it. Gemini Neon (Google) refereed the same draft in the same way, also without finding an error in the theorems; the other program mentioned in (a), the shift in the factorization and several arguments that had been missing are due to it.
Neither of them checked the large certificates behind (i)--(iii). The bounds (i)--(iii) come from \cite{Pod27b}, where the use of AI tools is described. No specialist has checked the proofs yet.


\begin{thebibliography}{99}
\bibitem{BDPX09}
S.~Boyd, P.~Diaconis, P.~Parrilo, and L.~Xiao, \emph{Fastest mixing Markov chain on graphs with symmetries}, SIAM J. Optim. \textbf{20} (2009), 792--819.

\bibitem{BDX04}
S.~Boyd, P.~Diaconis, and L.~Xiao, \emph{Fastest mixing Markov chain on a graph}, SIAM Rev. \textbf{46} (2004), 667--689.

\bibitem{CLP99}
F.~Chen, L.~Lov\'asz, and I.~Pak, \emph{Lifting Markov chains to speed up mixing}, Proc. 31st ACM Symposium on Theory of Computing (1999), 275--281.

\bibitem{DHN00}
P.~Diaconis, S.~Holmes, and R.~M.~Neal, \emph{Analysis of a nonreversible Markov chain sampler}, Ann. Appl. Probab. \textbf{10} (2000), 726--752.

\bibitem{Higham02}
N.~J.~Higham, \emph{Accuracy and Stability of Numerical Algorithms}, 2nd ed., SIAM, 2002.

\bibitem{JamesKerber81}
G.~James and A.~Kerber, \emph{The Representation Theory of the Symmetric Group}, Encyclopedia of Mathematics and its Applications \textbf{16}, Addison-Wesley, 1981.

\bibitem{Long27a}
C.~D.~Long, \emph{Optimal face selection with one step of memory on Rubik's Cube}, preprint, \href{https://hexagonmath.org/abs/2701.01778}{Hexagon:2701.01778}, January 2027.

\bibitem{Long27b}
C.~D.~Long, \emph{The leading error in Rubik's Cube scrambling and its signed cycle statistics}, draft, in the repository
\href{https://github.com/long-mathematics/rubiks-cube-analysis/blob/eeebe8579f736723702ada41b73e79a5c7235cbe/papers/edges/main.pdf}{github.com/long-mathematics/rubiks-cube-analysis}, \texttt{papers/edges}, commit \texttt{eeebe85}, 2 January 2027.

\bibitem{Pod27a}
D.~Poddubny, \emph{The spectral gap of the face-turn random walk on the Rubik's Cube group is $1/9$: an independent proof with a Lean formalization}, preprint, \href{https://doi.org/10.5281/zenodo.25883716}{doi:10.5281/zenodo.25883716}, January 2027.

\bibitem{Pod27b}
D.~Poddubny, \emph{Spectral gaps of Rubik's Cube walks: weighted half turns and the $n\times n\times n$ cube}, preprint, \href{https://hexagonmath.org/abs/2701.02076}{Hexagon:2701.02076}, \href{https://doi.org/10.5281/zenodo.25910735}{doi:10.5281/zenodo.25910735}, January 2027.

\bibitem{Qu26}
Y.~Qu, \emph{Rubik's Cube Scrambling: 3, 9, and 27}, preprint, arXiv:2612.50472, December 2026.
\end{thebibliography}
\end{document}